\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title{Hesitating walks in the octant ending on the thick diagonal}
\hypersetup{pdftitle={Hesitating walks in the octant ending on the thick diagonal},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 25 December 2026}
\maketitle
\begin{abstract}
We prove that the hesitating walks of length $2n$ in the octant $0\le y\le x$ that start at the origin and end on one of the lines $x=y$ and $x=y+1$ are equinumerous with the hesitating excursions of length $2n$ in the quadrant. Courtiel, Fusy, Lepoutre, and Mishna conjectured that these two families are in bijection, and this proves the enumerative form of the conjecture. The number of these walks is therefore the Baxter number $B_{n+1}$. The proof uses the reflection principle, two telescoping sums, and one linear relation between the coefficients of the powers of a Laurent polynomial. It does not give an explicit bijection. The theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $e_1=(1,0)$ and $e_2=(0,1)$. A \emph{hesitating walk} of length $2n$ is a sequence of $2n$ steps such that, for $1\le i\le n$, the steps with numbers $2i-1$ and $2i$ form one of the pairs
\[
 (e,0),\qquad (0,-f),\qquad (e,-f)\qquad\text{with } e,f\in\{e_1,e_2\}.
\]
All walks in this note start at the origin. A walk is in the \emph{quadrant} if all its points satisfy $x,y\ge0$. It is in the \emph{octant} if all its points satisfy $0\le y\le x$. These conditions also apply to the points between the two steps of a pair. An \emph{excursion} is a walk that ends at the origin.

\begin{theorem}\label{thm:main}
For every $n\ge0$ the following sets have the same number of elements:
\begin{enumerate}
\item[(a)] the hesitating excursions of length $2n$ in the quadrant;
\item[(b)] the hesitating walks of length $2n$ in the octant that end on the axis $y=0$;
\item[(c)] the hesitating walks of length $2n$ in the octant that end on $x=y$ or on $x=y+1$.
\end{enumerate}
\end{theorem}

Courtiel, Fusy, Lepoutre, and Mishna conjectured that the three families are in bijection \cite[Conjecture~4]{cflm}. They checked the numbers for $n\le50$, and they proved with an explicit bijection that (a) and (b) are equinumerous \cite[Theorem~3]{cflm}. Another proof of this part, by restriction of representations from $G_2$ to $\mathrm{SL}_3$, was given by Bostan, Tirrell, Westbury, and Zhang \cite[Theorem~4.9 and Proposition~4.5]{btwz}. The new part is that the number in (c) is the same. To our knowledge, no proof of this equality, computational or bijective, has appeared before. We prove the equality of the three numbers. This implies that bijections exist, but we do not describe one between (c) and the other two families, and a combinatorial bijection remains to be found.

For simple walks, with single steps $\pm e_1,\pm e_2$, the corresponding third family consists of the walks in the octant that end on $x=y$, and there bijections are known; see \cite{cflm}.

The number of elements of (a) is the Baxter number $B_{n+1}$, where
\[
 B_m=\sum_{k=0}^{m-1}\frac{\binom{m+1}{k}\binom{m+1}{k+1}\binom{m+1}{k+2}}{\binom{m+1}{1}\binom{m+1}{2}};
\]
see \cite[Proposition~24]{bcfmm}. Hence we obtain the following consequence, which was stated in \cite{cflm} as a consequence of the conjecture.

\begin{corollary}
Let $u_n$ and $v_n$ be the numbers of hesitating walks of length $2n$ in the octant that end on $x=y$ and on $x=y+1$, respectively. Then $u_n+v_n=B_{n+1}$.
\end{corollary}

For $n=0,1,\dots,6$ the pairs $(u_n,v_n)$ are $(1,0)$, $(1,1)$, $(3,3)$, $(10,12)$, $(40,52)$, $(177,245)$, $(847,1227)$, with sums $1,2,6,22,92,422,2074$.

\section{Reflection}\label{sec:reflection}
Put
\[
 S=(1+x+y)\Bigl(1+\frac1x+\frac1y\Bigr)-1=2+x+y+\frac1x+\frac1y+\frac xy+\frac yx .
\]
The monomials of $S$, with multiplicity, are the total displacements of the eight pairs of steps. Let $c(i,j)=c_n(i,j)$ be the coefficient of $x^iy^j$ in $S^n$. Since $S$ is invariant under $x\leftrightarrow y$ and under the substitution $(x,y)\mapsto(x,x/y)$, we have
\begin{equation}\label{eq:sym}
 c(i,j)=c(j,i)=c(i+j,-j).
\end{equation}
The two maps on the pairs $(i,j)$ generate a group of order $12$, the Weyl group of type $G_2$. We write $w_n(x,y)$ and $q_n(x,y)$ for the numbers of hesitating walks of length $2n$ that end at $(x,y)$ and lie in the octant and in the quadrant, respectively.

\begin{lemma}\label{lem:oct}
For $0\le y\le x$,
\begin{align*}
 w_n(x,y)={}&c(x,y)-c(x+1,y-1)+c(x+3,y-2)-c(x+4,y-2)\\
 &+c(x+5,y-1)-c(x+5,y)+c(x+4,y+2)-c(x+3,y+3)\\
 &+c(x+1,y+4)-c(x,y+4)+c(x-1,y+3)-c(x-1,y+2).
\end{align*}
For $x,y\ge0$,
\[
 q_n(x,y)=c(x,y)-c(x+2,y-1)-c(x-1,y+2)+c(x,y+3)+c(x+3,y)-c(x+2,y+2).
\]
\end{lemma}
\begin{proof}
Let $h_n(x,y)$ be the right side of the first formula, for all integers $x,y$. By \eqref{eq:sym},
\begin{equation}\label{eq:anti}
 h_n(y-1,x+1)=-h_n(x,y),\qquad h_n(x,-1)=0 .
\end{equation}
In particular, $h_n$ vanishes on the line $y=x+1$. Since $S$ is invariant under $(x,y)\mapsto(1/x,1/y)$, we have
\begin{equation}\label{eq:rec}
\begin{aligned}
 h_{n+1}(x,y)={}&2h_n(x,y)+h_n(x-1,y)+h_n(x+1,y)+h_n(x,y-1)+h_n(x,y+1)\\&+h_n(x-1,y+1)+h_n(x+1,y-1).
\end{aligned}
\end{equation}
We show $w_n=h_n$ on the octant by induction on $n$. For $n=0$ only the first term can be nonzero. Let $p=(x,y)$ be a point of the octant, and consider the last pair of a walk of length $2n+2$ that ends at $p$. The points before this pair are $p$ and its six neighbours in \eqref{eq:rec}, where $p$ occurs twice, for the pairs $(e_1,-e_1)$ and $(e_2,-e_2)$. If $y=x$, then the neighbour $(x-1,x+1)$ lies on $y=x+2$. Every other neighbour outside the octant lies on $y=-1$ or on $y=x+1$, and there $h_n$ vanishes. The point between the two steps of the pair is one of the two end points of the pair, except for the pairs $(e,-f)$, where it is $p+f$. The point $p+e_1$ is always in the octant, and $p+e_2$ is in the octant if and only if $y<x$.

Therefore, if $y<x$, every term of \eqref{eq:rec} counts the walks with the corresponding last pair, and $w_{n+1}(p)=h_{n+1}(p)$. If $y=x$, then the pairs $(e_1,-e_2)$ and $(e_2,-e_2)$ are not possible. Their terms in \eqref{eq:rec} are $h_n(x-1,x+1)$ and one of the two terms $h_n(x,x)$. The sum of these two terms is $0$ by \eqref{eq:anti}. So again $w_{n+1}(p)=h_{n+1}(p)$.

The proof of the second formula is the same. By \eqref{eq:sym} the right side vanishes for $x=-1$ and for $y=-1$. Every neighbour of $p$ outside the quadrant lies on one of these lines, and for $x,y\ge0$ both $p+e_1$ and $p+e_2$ are in the quadrant.
\end{proof}

This is the reflection principle for Weyl chambers \cite{gz}. The case $y=x$ needs the additional argument because a point between the two steps of a pair can leave the octant.

\section{Two sums}
By \eqref{eq:sym} every coefficient $c(i,j)$ is equal to a coefficient $c(i',j')$ with $i'\ge j'\ge0$. For example, $c(-1,2)=c(2,-1)=c(1,1)$. The second formula of Lemma~\ref{lem:oct} gives
\begin{equation}\label{eq:exc}
 q_n(0,0)=c(0,0)-2c(1,1)+2c(3,0)-c(2,2).
\end{equation}
The coefficients $c(i,j)$ are zero for all but finitely many $(i,j)$, so all sums below are finite.

\begin{lemma}\label{lem:axis}
$\displaystyle\sum_{x\ge0}w_n(x,0)=q_n(0,0)$.
\end{lemma}
\begin{proof}
For $y=0$ we apply $c(i,-j)=c(i-j,j)$ to the second to fifth terms in Lemma~\ref{lem:oct}. The result is
\begin{align*}
 w_n(x,0)={}&[c(x,0)-c(x+5,0)]-[c(x,1)-c(x+4,1)]+[c(x+1,2)-c(x-1,2)]\\
 &+[c(x+4,2)-c(x+2,2)]-[c(x+3,3)-c(x-1,3)]+[c(x+1,4)-c(x,4)].
\end{align*}
Every bracket telescopes in the sum over $x\ge0$, and we get
\[
 \sum_{i=0}^{4}c(i,0)-\sum_{i=0}^{3}c(i,1)-c(-1,2)-c(0,2)-c(2,2)-c(3,2)+\sum_{i=-1}^{2}c(i,3)-c(0,4).
\]
Here $c(-1,2)=c(1,1)$, $c(-1,3)=c(2,1)$, and $c(i,j)=c(j,i)$. After cancellation this is the right side of \eqref{eq:exc}.
\end{proof}

\begin{lemma}\label{lem:diag}
$\displaystyle\sum_{y\ge0}\bigl(w_n(y,y)+w_n(y+1,y)\bigr)=q_n(0,0)-R_n$, where
\[
 R_n=2c(2,0)+3c(3,0)-c(1,1)-3c(2,1)+c(3,1)-2c(2,2).
\]
\end{lemma}
\begin{proof}
Put $g_d(k)=c(k+d,k)$. We write all terms of $w_n(y,y)$ and $w_n(y+1,y)$ from Lemma~\ref{lem:oct} in this form with $d\ge0$, using $c(i,j)=c(j,i)$. The sum $w_n(y,y)+w_n(y+1,y)$ is
\begin{align*}
 &[g_0(y)-g_0(y+3)]+[g_1(y)-g_1(y+3)]+[2g_2(y+2)-g_2(y)-g_2(y-1)]\\
 &+[g_3(y+2)+g_3(y)-2g_3(y-1)]+[g_4(y-1)-g_4(y)]+[g_5(y-2)-g_5(y)]\\
 &+[g_6(y-1)-g_6(y)]+[g_7(y-1)-g_7(y-2)].
\end{align*}
The sum over $y\ge0$ is
\begin{align*}
 &c(0,0)+c(1,1)+c(2,2)+c(1,0)+c(2,1)+c(3,2)-c(1,-1)-2c(2,0)-2c(3,1)\\
 &-2c(2,-1)-c(3,0)-c(4,1)+c(3,-1)+c(3,-2)+c(4,-1)+c(5,-1)-c(5,-2).
\end{align*}
By \eqref{eq:sym} we have $c(1,-1)=c(1,0)$, $c(2,-1)=c(1,1)$, $c(3,-1)=c(3,-2)=c(2,1)$, $c(4,-1)=c(3,1)$, $c(5,-1)=c(4,1)$, and $c(5,-2)=c(3,2)$. So the sum is
\[
 c(0,0)-c(1,1)+c(2,2)+3c(2,1)-2c(2,0)-c(3,1)-c(3,0),
\]
and this is $q_n(0,0)-R_n$ by \eqref{eq:exc}.
\end{proof}

\section{The relation}
\begin{lemma}\label{lem:rel}
$R_n=0$ for all $n\ge0$.
\end{lemma}
\begin{proof}
Let $\theta_x=x\,\partial/\partial x$ and $\theta_y=y\,\partial/\partial y$. The operator
\[
 D=(\theta_yS)\,\theta_x-(\theta_xS)\,\theta_y
\]
is a derivation on Laurent polynomials, and $D(S)=0$. Hence $D(S^n)=0$. We have
\[
 \theta_xS=x-\frac1x+\frac xy-\frac yx,\qquad \theta_yS=y-\frac1y+\frac yx-\frac xy .
\]
The coefficient of $x^iy^j$ in $D(S^n)$ is therefore
\begin{align*}
 &i\,c(i,j-1)-i\,c(i,j+1)-j\,c(i-1,j)+j\,c(i+1,j)\\
 &+(i+j)\,c(i+1,j-1)-(i+j)\,c(i-1,j+1).
\end{align*}
Since $c(1,2)=c(2,1)$, for $(i,j)=(2,1)$ this is
\[
 2c(2,0)-2c(2,2)-c(1,1)+c(3,1)+3c(3,0)-3c(1,2)=R_n .\qedhere
\]
\end{proof}

Theorem~\ref{thm:main} follows from Lemmas~\ref{lem:axis}, \ref{lem:diag}, and~\ref{lem:rel}. We also checked the equality of the three numbers and of $B_{n+1}$ by computer for $n\le30$.

\section{The formal proof}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{d287e077be3fbf26b319fa50e92f9e3d737995e6}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statement is the following, with some symbols written in ASCII.
{\footnotesize
\begin{verbatim}
theorem conjecture_4 (n : Nat) :
  Nonempty (
    {w : List Pair // w.length = n /\ Stays Quadrant w /\ pos w = 0} ~=
    {w : List Pair // w.length = n /\ Stays Octant w /\ (pos w).2 = 0}) /\
  Nonempty (
    {w : List Pair // w.length = n /\ Stays Quadrant w /\ pos w = 0} ~=
    {w : List Pair // w.length = n /\ Stays Octant w /\
     ((pos w).1 = (pos w).2 \/ (pos w).1 = (pos w).2 + 1)})
\end{verbatim}
}
Here \texttt{Pair} is the type of the eight pairs of steps, \texttt{pos w} is the end point of the walk \texttt{w}, and \texttt{Stays R w} says that all points of \texttt{w} after the origin lie in the region \texttt{R}, including the points between the two steps of a pair. The symbol \verb|~=| stands for the type of bijections. The two formulas of Lemma~\ref{lem:oct} are the theorems \path{cnt_octant} and \path{cnt_quadrant} in \path{HesitatingWalk.lean}, and Lemma~\ref{lem:rel} is the theorem \texttt{relation} in \path{HesitatingCoeff.lean}. The formal proof does not use that (a) and (b) were known to be equinumerous. The file \path{Check/Hesitating.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The formula for the Baxter numbers is not formalized.

A search on 25 December 2026 (arXiv, Zenodo, GitHub, the list of papers that cite \cite{cflm} in OpenAlex, and the web) found no proof of the equality of (a) and (c).

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}